\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=1.12in,vmargin=1.03in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{teal}{HTML}{075E61}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Invariant measures on smooth sequences: one or infinitely many},
 pdfauthor={Johnny Paglino}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{conjecture}{Conjecture (Dekking)}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Erg}{\mathcal{E}}
\newcommand{\Lab}{\mathcal{Z}}
\newcommand{\al}{\{1,2\}}
\title[Invariant measures on smooth sequences]{Invariant measures on smooth sequences:\\ one or infinitely many}
\author{Johnny Paglino}

\date{January 2027}
\begin{document}
\raggedbottom
\begin{abstract}
A two-sided sequence over $\{1,2\}$ is smooth if its run lengths, their
run lengths, and so on, all lie in $\{1,2\}$. Dekking defined a
shift-invariant probability $\nu$ on the smooth sequences and conjectured
that it is the only one. This would give the letter 2 the frequency $1/2$
in the Kolakoski sequence. We prove that the number of ergodic measures is
one or infinite. It is one exactly when $\nu$ is ergodic and isolated among
the ergodic measures, so the conjecture depends only on $\nu$ and its
neighbourhood. Every other ergodic measure is singular to $\nu$. We also
show that a typical window of length $n$ has $\nu$-probability
$n^{-\alpha+o(1)}$ with one constant $2.7095<\alpha<2.7096$, where the lower bound
is computer-assisted. If $\nu$ is ergodic, then $\alpha=\log3/\log(3/2)$. The
conjecture stays open, and nothing follows for the frequency of 2 in the
Kolakoski sequence.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Smooth sequences and Dekking's measure}
A \emph{run} is a maximal block of equal letters. The Kolakoski sequence
\cite{Oldenburger,Kolakoski}
\[
 K=1221121221221121\ldots
\]
gives the lengths of its own runs. Keane \cite{Keane} asked whether the letter 2
has the frequency $1/2$ in it. This is still open.

Let $x\in\al^{\Z}$ be a sequence whose runs all have length 1 or 2. Its
\emph{derivative} $\Delta x\in\al^{\Z}$ lists the run lengths of $x$; the run
through site 0 gets the index 0. The sequence $x$ is \emph{smooth} if
$\Delta$ can be applied to it for ever. Let $X$ be the set of smooth
sequences, $S$ the shift, $(Sx)_n=x_{n+1}$, and $C$ the exchange of the
letters 1 and 2. The sequences with run lengths 1 and 2 form a closed set, and
$\Delta$ is continuous on it. So $X$ is compact, and it is invariant
under $S$ and $C$. It was called the full Kolakoski shift in \cite{MWW1}.
Let $\M$ be the set of $S$-invariant Borel probabilities on $X$, with the
weak* topology, and $\Erg\subset\M$ the set of the ergodic ones.

For a finite word $w$ with runs of length at most 2 let $w'$ be the word of
its run lengths, where the first and the last letter are deleted if they
are 1. If this leads from $w\neq\varepsilon$ to the empty word $\varepsilon$
in finitely many steps, let $v$ be the last nonempty word on the way and $D(w)$ the
number of steps from $w$ to $v$. Dekking \cite{Dekking} showed that there is a measure
$\nu\in\M$ with
\begin{equation}\label{eq:dekking}
 \nu[w]=\frac1{(1+|v|)\,3^{D(w)}}
\end{equation}
for these words, and $\nu[w]=0$ for all others. Here $[w]$ is the
event that $w$ is read from a given site on. For example, $\nu[1]=\nu[2]=\frac12$
and $\nu[12]=\frac13$.

\begin{conjecture}
$\nu$ is the only $S$-invariant probability on $X$.
\end{conjecture}

Suppose that this is true. Then every word $w$ occurs in every
smooth sequence with the uniform frequency $\nu[w]$, and in particular the
answer to Keane's question is yes. This is why one would like to know how the
conjecture could fail.

\subsection{Results}

\begin{theorem}\label{thm:one}
\begin{itemize}
\item[\textup{(a)}] Every ergodic measure $\eta\ne\nu$ on $X$ is singular to $\nu$.
\item[\textup{(b)}] If $\nu$ is not ergodic, then its ergodic decomposition has no
atoms. So $X$ has uncountably many ergodic measures.
\item[\textup{(c)}] If $\nu$ is ergodic and $X$ has another ergodic measure, then $\nu$
is the weak* limit of a sequence of ergodic measures different from $\nu$.
\end{itemize}
Hence the number of ergodic measures on $X$ is $1$ or infinite, and it is $1$
if and only if $\nu$ is ergodic and isolated in $\Erg$.
\end{theorem}

A failure of the conjecture can therefore not be a single exception. One further
ergodic measure forces infinitely many, and if $\nu$ is ergodic, there are some
arbitrarily close to $\nu$. Conversely, a proof of the conjecture needs two
statements about $\nu$ and its neighbourhood: that $\nu$ is ergodic, and that some
neighbourhood of $\nu$ contains no other ergodic measure.

The second theorem measures how thinly $\nu$ is spread. For $x\in X$ and
$n\ge1$ let $x_{[-n,n]}$ be the window $x_{-n}\ldots x_n$.

\begin{theorem}\label{thm:two}
There is a constant $\alpha$ such that for $\nu$-almost every $x$
\[
 \nu[x_{[-n,n]}]=n^{-\alpha+o(1)}\qquad(n\to\infty).
\]
Here $o(1)$ depends on $x$.
The same holds for the one-sided windows $x_0\ldots x_n$ and $x_{-n}\ldots x_0$.
\begin{itemize}
\item[\textup{(a)}] $2.7095<\alpha\le\log3/\log(3/2)=2.70951\ldots$. The lower bound is
computer-assisted: it rests on one finite sum with $2^{18}$ terms.
\item[\textup{(b)}] If $\nu$ is ergodic, then $\alpha=\log3/\log(3/2)$.
\end{itemize}
\end{theorem}

The number $\log3/\log(3/2)$ is the exponent that Dekking \cite{Dekking} conjectured for the
growth of the number of smooth words of length $n$; for recent results on this number see \cite{CH1}.
By Theorem~\ref{thm:two}, the conjecture on $\nu$ makes a precise
prediction: typical windows have polynomially small frequencies, with exactly this exponent. If
$\alpha$ were smaller than $\log3/\log(3/2)$, then by (b) $\nu$ would not be ergodic, and by
Theorem~\ref{thm:one}(b) there would be uncountably many ergodic measures. We do not
know whether $\alpha=\log3/\log(3/2)$.

\subsection{What stays open}
We decide neither whether $\nu$ is ergodic nor whether $\nu$ is isolated in
$\Erg$. So Dekking's conjecture stays open, and both cases, one and
infinitely many, remain possible for $X$. Theorem~\ref{thm:two} is a statement about
$\nu$-typical sequences. It says nothing about a single given sequence.
In particular, nothing follows from this paper for the frequency of 2 in
$K$, or for the question whether $K$ contains all smooth words.

\subsection{Related work}
Dekking's measure and the conjecture are from \cite{Dekking}. We know this work in the form of the
preprint of 1995, where they are on pages 8 and 9. Sing \cite{Sing} has the
corresponding measure for all alphabets of two letters. The coding of a smooth sequence by
the labels of Section~\ref{sec:tiles} is due to Mitchell, Walton and
Whittaker \cite[Proposition 3.1]{MWW1}, who prove that it is a homeomorphism and use it to show
that $X$ is chain mixing.

Cassaigne and Henry \cite[Conjecture 1.20]{CH2} extended the conjecture of unique
ergodicity to all alphabets $\{a,b\}$ with $a+b$ odd. For some of these
alphabets it is false. Our paper \cite{mixed} (public since 23 December 2026) shows that the
smooth sequences over $\{1,b\}$ are neither minimal nor uniquely ergodic if 8
divides $b$. Mitchell, Walton and Whittaker \cite[Theorem B]{MWW2} (30 December 2026)
prove much more about these alphabets: the shift of smooth sequences over $\{1,8n\}$, $n\ge1$,
contains infinitely many pairwise disjoint minimal subsystems, each
uniquely ergodic and generated by a primitive morphic sequence. In particular it has infinitely
many ergodic measures. They also show that for odd $n$ it is topologically transitive.
For 16 dividing $b$, a computer-assisted note of ours \cite{means} (26 December 2026) gives
continuum many ergodic measures. Over $\{1,3\}$, Jamet, Marcovici, Poirier and de la Rue
\cite{JMPR} find a uniquely ergodic subshift for each sequence of types of the derivatives.

The results on measures just quoted are about other alphabets, and they construct measures. Theorem~\ref{thm:one} is about
$\{1,2\}$, where to our knowledge no ergodic measure other than possibly $\nu$ is known, and it says what one further
ergodic measure would imply. It was first made public on 19 December 2026 (Section~\ref{sec:availability}). To our knowledge
\cite{MWW2} and the present work are independent. There is a point of contact in two propositions of \cite{MWW2} that hold for
every alphabet, so also for $\{1,2\}$. By \cite[Proposition 2.4]{MWW2}, a minimal subsystem $N$ has one or two minimal
subsystems above it with respect to $\Delta$, and it has one exactly if $N$ is minimal for $S^2$. Proposition 4.4 of \cite{MWW2}
deduces infinitely many minimal subsystems from one that is periodic under $\Delta$ and not invariant under $C$.
Lemma~\ref{lem:step} below is the analogue of the first statement for measures, with the eigenvalue $-1$ in place of the failure
of minimality for $S^2$. Our proof of
Theorem~\ref{thm:one} needs no periodicity, but it uses the measure $\nu$.

To our knowledge, Theorems~\ref{thm:one} and \ref{thm:two} are new. Our
search of the literature was not exhaustive.

\subsection{Overview of the proof}\label{sec:idea}
Follow the site 0 through the derivatives of $x$. At each level record the
letter and the place of the site in its run. This gives a sequence of labels,
each with three possible values. Under $\nu$ the labels are independent and uniform.

\emph{Theorem~\ref{thm:one}.} Every invariant measure $\mu$ has a derivative
$D\mu$. Conversely, a measure $\theta$ can be expanded: take a sequence with law $\theta$ as the run
lengths of a new one, and choose the first letter by a fair coin. Each expansion with a fair
coin makes one more label uniform and independent, whatever the
measure was at the start. So after many expansions any measure is close to $\nu$.
Suppose now that $\mu\ne\nu$ is ergodic. Its $k$th expansion is a mixture of ergodic
measures whose $k$th derivative is $\mu$. None of them is $\nu$, because the derivatives of
$\nu$ are $\nu$. So $\nu$ is a limit of mixtures of other ergodic measures. If $\nu$ is ergodic, it is
an extreme point of $\M$, and then a theorem of Milman says that $\nu$ is a
limit of such ergodic measures themselves. If $\nu$ is not ergodic, we show that none of its
components has positive mass. Indeed, an ergodic $\eta\neq\nu$ has infinitely many levels
at which the labels above determine the letter. Under $\nu$ such a prediction is right with
probability at most $2/3$ each time. So $\eta$ and $\nu$ are singular.

\emph{Theorem~\ref{thm:two}.} The labels up to level $h$ describe a block of $x$ around site 0, the
\emph{$h$-tile}. A given set of labels has probability
$\frac12 3^{-h}$. The length of the $h$-tile grows like $e^{\gamma h}$ with a constant $\gamma$. So a
window of length $n$ is worth about $(\log n)/\gamma$ labels, and its probability
is $n^{-\log3/\gamma+o(1)}$.

\section{Tiles and addresses}\label{sec:tiles}

For $x\in X$ put $x^{(i)}=\Delta^ix$ and $c_i=x^{(i)}_0$, for $i\ge0$. Let $k_i$ be
the number of sites to the left of site 0 in the run of $x^{(i)}$ that
contains site 0. This run has length $c_{i+1}$, so $0\le k_i<c_{i+1}$, and the \emph{label}
\[
 Z_{i+1}=(c_{i+1},k_i)\quad\text{lies in}\quad \Lab=\{(1,0),(2,0),(2,1)\}.
\]
The \emph{$h$-address} of $x$ is $(c_0;Z_1,\ldots,Z_h)$, and the \emph{address} of $x$ is
$(c_0;Z_1,Z_2,\ldots)$. Note that $c_i$ is a coordinate of $Z_i$ for $i\ge1$. So the address of
$x^{(i)}$ is $(c_i;Z_{i+1},Z_{i+2},\ldots)$, and for $i\geq 1$ it is a function of $Z_i,Z_{i+1},\ldots$.

The \emph{$0$-tiles} of $x$ are its sites. An \emph{$(i+1)$-tile} is the union of the
$i$-tiles that belong to one run of $x^{(i)}$. So the $i$-tiles are intervals that partition
$\Z$, they correspond to the letters of $x^{(i)}$, and each has at most $2^i$ sites. We call the
letter of $x^{(i)}$ the \emph{letter} of the tile. Let $Q_i=Q_i(x)$ be the $i$-tile of site 0 and
$L_i$ its length. Then $Q_{i+1}$ consists of $c_{i+1}$ tiles of level $i$, and $k_i$ of them lie to the left of
$Q_i$. Since $x$ contains neither $111$ nor $222$, and the same is true for all $x^{(i)}$, any three
consecutive letters of $x^{(i)}$ have a sum of at least 4 and at most 5.

Let $X_0$ be the set of all $x\in X$ whose tiles $Q_h(x)$ exhaust $\Z$. The left end of $Q_{i+1}$ is
not that of $Q_i$ exactly if $Z_{i+1}=(2,1)$, and the right end moves exactly if $Z_{i+1}=(2,0)$. So
$x\in X_0$ if and only if both labels $(2,0)$ and $(2,1)$ occur infinitely often.

Let $h\ge1$, and let $l_i$ be the letter of the leftmost $i$-tile of $Q_h$. The \emph{type} of $Q_h$ is
\[
 U_h=(c_h;l_{h-1},\ldots,l_1).
\]
There are $2^h$ types. Let $j_h$ be the number of sites of $Q_h$ to the left of 0.

\begin{lemma}\label{lem:address}
\begin{itemize}
\item[\textup{(a)}] The word of $x$ on $Q_h$ is determined by $(U_h,l_0)$, and $L_h$ is
determined by $U_h$. The map that sends an $h$-address to $(U_h,l_0,j_h)$ is a well-defined bijection from
the $2\cdot3^h$ elements of $\al\times\Lab^h$ onto the set of all triples
$(u,l,j)$ with $0\le j<L_h(u)$.
\item[\textup{(b)}] The address map is a bijection from $X_0$ onto the set of the sequences in
$\al\times\Lab^{\mathbb N}$ in which $(2,0)$ and $(2,1)$ occur infinitely often.
\item[\textup{(c)}] $X_0$ is $S$-invariant.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Let row $i$, $0\le i\le h$, be the word of the letters of the $i$-tiles in $Q_h$. Row $h$ is the
letter $c_h$. For $i<h$, row $i$ has the run lengths given by row $i+1$, its letters alternate from
run to run, and its first letter is $l_i$. So $(U_h,l_0)$ determines all rows, and every choice
of these letters is possible. The length $L_h$ is the sum of the letters of row 1. So it
depends on $U_h$ only.

In each row mark the letter of the tile $Q_i$. Given an $h$-address, we read the rows from the
top. Suppose that row $i+1$ and the place $p=0,1,\ldots$ of its mark are known. The mark of row $i$ lies in the
run number $p$, with $k_i$ letters of the run before it, and it is $c_i$. So
$l_i=c_i$ if $p$ is even and $l_i=3-c_i$ if $p$ is odd. This gives row $i$ and the place of its
mark. In the end we have $(U_h,l_0)$ and $j_h$. Conversely, $(U_h,l_0)$ gives all rows, the site number
$j_h$ gives the marks in all rows, and so the numbers $c_i$ and $k_i$.

(b) By (a) the $h$-address gives the word of $x$ on $Q_h$ and the place of site 0 in it. So on
$X_0$ the address determines $x$. Conversely, let a sequence $(c_0;Z_1,\ldots)$ with
infinitely many $(2,0)$ and $(2,1)$ be given. By (a) each $h$-address gives rows
$0,\ldots,h$ with marks. The reading from the top shows that the rows for $h$ are the parts of the
rows for $h+1$ below the mark in row $h$. So the rows grow consistently, and by the assumption they
grow to both sides without end. In the limit, row $i+1$ lists the run lengths of row $i$, because two
neighbouring runs of row $i$ lie in the rows for some $h$. So row 0 is a point of $X$ with
the given address, and it lies in $X_0$.

(c) If the tiles $Q_h(x)$ exhaust $\Z$, then site 1 lies in $Q_h(x)$ for large $h$. So
$Q_h(Sx)=Q_h(x)-1$ for large $h$, and these sets exhaust $\Z$ too. The same argument applies to site $-1$.
\end{proof}

\section{Dekking's measure}\label{sec:nu}

Choose $c_0$ uniformly in $\al$ and $Z_1,Z_2,\ldots$ uniformly in $\Lab$, all
independent. Almost surely $(2,0)$ and $(2,1)$ occur infinitely often. So by
Lemma~\ref{lem:address}(b) this is almost surely the address of a unique point of $X_0$. Let $\nu$ be
the law of this point. Each $h$-address has the $\nu$-mass $\frac12 3^{-h}$.

\begin{lemma}\label{lem:nu}
\begin{itemize}
\item[\textup{(a)}] Given $(U_h,l_0)$, the offset $j_h$ is uniform on
$\{0,\ldots,L_h-1\}$ under $\nu$. Moreover $\E_\nu[1/L_h]=(2/3)^h$ and
$\nu(Q_h\not\supseteq[-n,n])\le2n(2/3)^h$.
\item[\textup{(b)}] $\nu$ is invariant under $S$ and $C$.
\item[\textup{(c)}] For $a\in\al$, $k\in\{0,1\}$ and a Borel set $E\subseteq X$,
\begin{equation}\label{eq:one-step}
 \nu\{x_0=a,\ k_0=k,\ \Delta x\in E\}=\tfrac13\,\nu(E\cap\{y:y_0>k\}).
\end{equation}
So for every $i\ge1$ the law of $x^{(i)}$ under $\nu$ is $\nu^*=\frac{2y_0}3\,\nu(dy)$.
\item[\textup{(d)}] $\nu$ satisfies \eqref{eq:dekking}. So it is Dekking's measure.
\end{itemize}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:address}(a) all triples $(u,l,j)$ have the mass
$\frac12 3^{-h}$, and for given $(u,l)$ there are $L_h(u)$ of them. So $j_h$ is uniform, and
\[
 \E_\nu[1/L_h]=\sum_{u,l}\frac{L_h(u)}{2\cdot3^h}\cdot\frac1{L_h(u)}=\frac{2\cdot2^h}{2\cdot3^h}.
\]
If $Q_h\not\supseteq[-n,n]$, then $j_h<n$ or $j_h>L_h-1-n$. Given $(U_h,l_0)$ this has probability at most
$2n/L_h$. Now take the mean.

(b) Let $f$ be a bounded function of the coordinates in $[-m,m]$. Given $(U_h,l_0)$, compare the means of $f$
and $f\circ S$ over the $L_h$ offsets. If $m\le j\le L_h-2-m$, the value of $f\circ S$ at the offset $j$ is
that of $f$ at $j+1$. The remaining terms, at most $2m+1$ in each mean, give
$|\E_\nu[f\circ S]-\E_\nu[f]|\le2(2m+1)\|f\|_\infty(2/3)^h$. Let $h\to\infty$.
The map $C$ changes $c_0$ and keeps all $Z_i$.

(c) Let first $E\subseteq\{y_0=c\}$ with $c>k$. The event requires $c_0=a$ and $Z_1=(c,k)$, which has probability
$1/6$. Given this, the address of $\Delta x$ is $(c;Z_2,Z_3,\ldots)$, so $\Delta x$ has the law
$\nu(\,\cdot\mid y_0=c)$. The mass is $\frac16\cdot2\nu(E)$. For general $E$ sum over $c$. The law
of $x^{(1)}$ follows by summing over $a$ and $k$. For $i\ge1$ the address of $x^{(i)}$ is
$(c_i;Z_{i+1},\ldots)$, where $c_i$ is a coordinate of $Z_i$. So its law does not depend on $i$.

(d) As $c_0$ is uniform, $\nu[1]=\nu[2]=\frac12$. If $w$ has a run longer than 2, then
$\nu[w]=0$. Let $w$ be any other word with at least two letters. We show that
\begin{equation}\label{eq:third}
 \nu[w]=\tfrac13\nu[w'],\qquad\nu[\varepsilon]=1.
\end{equation}
If $w=aa$, the event that $w$ stands at sites 0 and 1 is $x_0=a$, $k_0=0$, $(\Delta x)_0=2$. By \eqref{eq:one-step} its mass
is $\frac13\nu[2]$, and $w'=2$. Otherwise let $r,r^*\in\al$ be the lengths of the
first and the last run of $w$, and $u_1,\ldots,u_m$ the lengths of the others. Put the last letter of the first run at
site 0. With $y=\Delta x$ the event is $x_0=w_1$, $k_0=y_0-1$, $y_0\ge r$, $y_1\ldots y_m=u_1\ldots u_m$ and
$y_{m+1}\ge r^*$. By \eqref{eq:one-step}, summed over the values of $y_0$, its mass is
$\frac13\nu\{y_0\ge r,\,y_1\ldots y_m=u_1\ldots u_m,\,y_{m+1}\ge r^*\}$. A condition $y\ge1$ is void, and
$y\ge2$ means $y=2$. So this is $\frac13\nu[w']$.

Since $|w'|<|w|$ in \eqref{eq:third}, repeated use ends at $\varepsilon$, at a letter, or at a
word with a run longer than 2. If it ends with mass 0, then $w$ is not one of the words for which
\eqref{eq:dekking} is claimed. Otherwise the last nonempty word $v$ satisfies $v'=\varepsilon$, so
$v$ is a letter, or $12$ or $21$. These have the masses $\frac12$ and $\frac13$, that is, $1/(1+|v|)$.
\end{proof}

\section{Derivatives and expansions of invariant measures}\label{sec:measures}

Let $B=\{x\in X:x_{-1}\ne x_0\}=\{k_0=0\}$ be the set of run starts. No point of $X$ is constant, so
$\mu(B)>0$ for every $\mu\in\M$. Let $D\mu$ be the law of $\Delta x$ under
$\mu(\,\cdot\mid B)$, and let $b(\mu)=\int x_0\,d\mu$ be the mean letter. As
any three consecutive letters contain a 1 and a 2,
\begin{equation}\label{eq:mean}
 \tfrac43\le b(\mu)\le\tfrac53\qquad(\mu\in\M).
\end{equation}
By Lemma~\ref{lem:nu}(c) with $k=0$, $D\nu=\nu$.

\begin{lemma}\label{lem:derive}
Let $\mu\in\M$.
\begin{itemize}
\item[\textup{(a)}] $D\mu\in\M$, and $\mu(B)=1/b(D\mu)\le\frac34$. If $\mu$ is ergodic, so is $D\mu$.
\item[\textup{(b)}] For every $n\geq0$ the law of $x^{(n)}$ under $\mu$ has a bounded density with respect to $D^n\mu$.
\item[\textup{(c)}] $\mu(Q_n\not\supseteq[-r,r])\le2r(3/4)^n$ for $n,r\ge0$. So $\mu(X_0)=1$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Let $T:B\to B$ be the first return map. It goes from one run start to the next, so
\begin{equation}\label{eq:T}
 \Delta(Tx)=S\Delta x,\qquad (Tx)_0=3-x_0.
\end{equation}
$T$ preserves $\mu(\,\cdot\mid B)$ and is ergodic for it if $\mu$ is ergodic. So $D\mu$ is $S$-invariant, and it is
ergodic if $\mu$ is. The return time is $(\Delta x)_0$. By Kac's formula $\mu(B)\,b(D\mu)=1$. Use
\eqref{eq:mean}.

(b) The run that starts at $x\in B$ has $(\Delta x)_0$ sites, and $\Delta$ has the same value at all of
them. So the law of $\Delta x$ under $\mu$ is $(y_0/b(D\mu))\,D\mu(dy)$, with a density of at most $\frac32$. By
induction the law of $x^{(n)}$ is at most $(3/2)^nD^n\mu$.

(c) We have $k_i(x)=k_{i-1}(\Delta x)$. So
$\mu(k_0=\cdots=k_{n-1}=0)=\mu(B)\cdot D\mu(k_0=\cdots=k_{n-2}=0)$, and by induction and (a) this is at most $(3/4)^n$.
The event says that an $n$-tile starts at site 0. If $Q_n\not\supseteq[-r,r]$, then an $n$-tile starts at
one of the $2r$ sites $-r+1,\ldots,r$. This gives the first claim. As $Q_n$ increases with $n$, for each $r$
the event that no $Q_n$ contains $[-r,r]$ has mass 0.
\end{proof}

For $y\in X$ and $c\in\al$ let $E_c(y)$ be the sequence with run lengths $y_k$, $k\in\Z$, whose run number 0
starts at site 0 and has the letter $c$. So $\Delta E_c(y)=y$ and $E_c(y)\in X$. The
\emph{expansion} $F\theta$ of $\theta\in\M$ is
\[
 F\theta(A)=\frac1{b(\theta)}\int\frac12\sum_{c=1}^2\ \sum_{0\le s<y_0}1_A\bigl(S^sE_c(y)\bigr)\,d\theta(y).
\]

\begin{lemma}\label{lem:expand}
Let $\theta\in\M$.
\begin{itemize}
\item[\textup{(a)}] $F\theta\in\M$ is invariant under $C$, and $DF\theta=\theta$. For $a\in\al$, $k\in\{0,1\}$ and $E$ Borel,
\[
 F\theta\{x_0=a,\ k_0=k,\ \Delta x\in E\}=\frac{\theta(E\cap\{y_0>k\})}{2b(\theta)}.
\]
\item[\textup{(b)}] $F\nu=\nu$.
\item[\textup{(c)}] For $k\ge1$ all $(k-1)$-addresses have under $F^k\theta$ the same mass as under $\nu$. So for every set $W$ that
depends only on the coordinates in $[-r,r]$,
\[
 |F^k\theta(W)-\nu(W)|\le2r\left(\tfrac34\right)^{k-1}.
\]
In particular $F^k\theta\to\nu$ in the weak* topology, uniformly in $\theta\in\M$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) We have $S^{y_0}E_c(y)=E_{3-c}(Sy)$, and $(y,c)\mapsto(Sy,3-c)$ preserves the product of $\theta$ and the
uniform law on $\al$. So for bounded $f$ the sum over $s$ of $f\circ S-f$ telescopes to
$f(E_{3-c}(Sy))-f(E_c(y))$, which has mean 0. Hence $F\theta$ is invariant. $C$ exchanges
$E_1(y)$ and $E_2(y)$. The point $x=S^sE_c(y)$, $0\le s<y_0$, has $x_0=c$, $k_0=s$ and $\Delta x=y$. This gives the formula.
For $k=0$, summed over $a$, it says that $F\theta(B\cap\Delta^{-1}E)=\theta(E)/b(\theta)$. So $DF\theta=\theta$.

(b) As $b(\nu)=\frac32$, the formula in (a) is \eqref{eq:one-step}. Since $x=S^{k_0}E_{x_0}(\Delta x)$, every
Borel set is a finite disjoint union of such events.

(c) Suppose that under some $\theta\in\M$ all $h$-addresses have the mass
$\frac12 3^{-h}$. Then $x_0$ is uniform and $b(\theta)=\frac32$. By (a), the $F\theta$-mass of the $(h+1)$-address
\[
 (a;(c,k),z_2,\ldots,z_{h+1})
\]
is $\frac13$ of the $\theta$-mass of the $h$-address $(c;z_2,\ldots,z_{h+1})$. So all
$(h+1)$-addresses have the mass $\frac12 3^{-h-1}$ under $F\theta$. For every $\theta\in\M$ this can be started at
$F\theta$ with $h=0$, since $F\theta$ is invariant under $C$. So the first claim follows by induction. The $(k-1)$-address
determines whether $Q_{k-1}\supseteq[-r,r]$, and if so, it determines the coordinates in
$[-r,r]$. So $F^k\theta(W)$ and $\nu(W)$ differ by at most the mass of
$Q_{k-1}\not\supseteq[-r,r]$, which is the same for both measures. Use Lemma~\ref{lem:derive}(c).
\end{proof}

We call an ergodic measure $\theta\in\Erg$ \emph{locked} if it has the eigenvalue $-1$: there is a measurable $f:X\to\{1,-1\}$ with
$f\circ S=-f$ $\theta$-almost everywhere.

\begin{lemma}\label{lem:step}
Let $\mu\in\Erg$ and $\theta=D\mu$.
\begin{itemize}
\item[\textup{(a)}] If $\theta$ is not locked, then $\mu=F\theta$.
\item[\textup{(b)}] If $\theta$ is locked, then there is a Borel map $a:X\to\al$ with $x_0=a(\Delta x)$ for $\mu$-almost every $x$.
\end{itemize}
\end{lemma}

\begin{proof}
Let $\mu_B=\mu(\,\cdot\mid B)$.

(a) Let $g(y)$ be the conditional mean of $(-1)^{x_0}$ given $\Delta x=y$ under $\mu_B$. By \eqref{eq:T} and the invariance of
$\mu_B$ under $T$, $g(Sy)=-g(y)$ for $\theta$-almost every $y$. So $|g|$ is invariant, hence constant. If the constant were not
0, then $g/|g|$ would show that $\theta$ is locked. So $g=0$: under $\mu_B$ the letter $x_0$ is uniform and independent of
$\Delta x$. Since $\mu$ is recovered from $\mu_B$ by following each run, $\mu=F\theta$.

(b) Let $f$ be as in the definition of locked. By \eqref{eq:T} the function $(-1)^{x_0}f(\Delta x)$ on $B$ is
$T$-invariant. As $T$ is ergodic for $\mu_B$, it is constant. So $x_0$ is a function of $\Delta x$ almost
everywhere on $B$. Neither $x_0$ nor $\Delta x$ changes along a run. So the same holds $\mu$-almost everywhere.
\end{proof}

\begin{lemma}\label{lem:locked}
Let $\mu\in\Erg$. If no $D^n\mu$ with $n\ge1$ is locked, then $\mu=\nu$. If $\mu\ne\nu$, then $D^n\mu$ is locked for infinitely many $n$.
\end{lemma}

\begin{proof}
In the first case Lemma~\ref{lem:step}(a) gives $\mu=F^k(D^k\mu)$ for all $k\geq1$. By
Lemma~\ref{lem:expand}(c) the right side tends to $\nu$. So $\mu=\nu$.

Now suppose that $D^n\mu$ is locked for finitely many $n$ only. Then there is $m\ge0$ such that $D^n\mu$ is not locked for
$n>m$, and the first part, applied to $D^m\mu$, gives $D^m\mu=\nu$. So $\nu$ is ergodic. It is not
locked, since $\nu=D\nu=D^{m+1}\mu$. If $m\ge1$, then $D^{m-1}\mu$ has the derivative $\nu$, and by Lemmas~\ref{lem:step}(a)
and \ref{lem:expand}(b) $D^{m-1}\mu=F\nu=\nu$. Repeating this we get $\mu=\nu$.
\end{proof}

\section{Proof of Theorem \ref{thm:one}}\label{sec:proof}

\begin{proof}[Proof of \textup{(a)}]
Let $\eta\in\Erg$, $\eta\ne\nu$. By Lemma~\ref{lem:locked} there are $1\le m_1<m_2<\cdots$ such that $D^{m_j+1}\eta$ is
locked. Lemma~\ref{lem:step}(b), applied to $D^{m_j}\eta$, gives a Borel map $a_j$ with $z_0=a_j(\Delta z)$ for $D^{m_j}\eta$-almost
every $z$. By Lemma~\ref{lem:derive}(b) the law of $x^{(m_j)}$ under $\eta$ is absolutely continuous with respect to
$D^{m_j}\eta$. So
\[
 c_{m_j}=a_j\bigl(x^{(m_j+1)}\bigr)\qquad\text{for $\eta$-almost every $x$.}
\]
For $x\in X_0$ the point $x^{(m_j+1)}$ lies in $X_0$, and it is a function of its address, hence of the
labels $Z_m$ with $m>m_j$. This function is Borel, since the address map is continuous and injective on the Borel set
$X_0$. So there is a Borel function $\tilde a_j$ with values in $\al$ such that the event
\[
 G_j=\bigl\{x\in X_0:\ c_{m_j}=\tilde a_j(Z_{m_j+1},Z_{m_j+2},\ldots)\bigr\}
\]
has $\eta(G_j)=1$, by Lemma~\ref{lem:derive}(c).

Since $m_j\ge1$, the letter $c_{m_j}$ is a coordinate of $Z_{m_j}$. So under $\nu$ it is independent of the labels
$Z_m$ with $m>m_j$. It is 1 with probability $\frac13$ and 2 with probability $\frac23$. So the conditional probability of $G_j$,
given these labels, is at most $\frac23$. For $i>j$ the event $G_i$ depends only on labels
$Z_m$ with $m\ge m_i>m_j$. Hence
\[
 \nu(G_1\cap\cdots\cap G_J)\le\tfrac23\,\nu(G_2\cap\cdots\cap G_J)\le\cdots\le\left(\tfrac23\right)^J.
\]
So $G=\bigcap_jG_j$ has $\eta(G)=1$ and $\nu(G)=0$.
\end{proof}

We use the ergodic decomposition \cite{Phelps}: every $\lambda\in\M$ is $\int\xi\,dP(\xi)$ for a unique probability $P$ on $\Erg$.

\begin{proof}[Proof of \textup{(b)}]
Let $\nu=\int\xi\,d\rho(\xi)$ be the ergodic decomposition of $\nu$, and suppose that $\rho\{\xi\}=w>0$ for some
$\xi\in\Erg$. Then $w\,\xi\le\nu$. So $\xi$ is not singular to $\nu$, and by (a) $\xi=\nu$. Hence $\nu$ is
ergodic. So if $\nu$ is not ergodic, then $\rho$ has no atoms. A probability without atoms
gives every countable set the mass 0. So $\Erg$ is uncountable.
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
Let $\nu$ be ergodic and $\mu\in\Erg$, $\mu\ne\nu$. For $k\ge1$ put $\lambda_k=F^k\mu$, and let
$\lambda_k=\int\xi\,dP_k(\xi)$ be its ergodic decomposition. By Lemma~\ref{lem:expand}(a), $D^k\lambda_k=\mu$.

\emph{$D^k\xi=\mu$ for $P_k$-almost every $\xi$.} For $\lambda=\int\xi\,dP(\xi)$ in $\M$ and a Borel set $E$ we have
$\lambda(B\cap\Delta^{-1}E)=\int\xi(B)\,D\xi(E)\,dP(\xi)$. So
\[
 D\lambda=\int D\xi\ \frac{\xi(B)}{\lambda(B)}\,dP(\xi).
\]
The density $\xi(B)/\lambda(B)$ is positive, and $D\xi$ is ergodic. Apply this $k$ times. So $\mu=D^k\lambda_k$ is the mean of the
ergodic measures $D^k\xi$ with respect to a probability that has the same null sets as $P_k$. Since $\mu$ is ergodic and the
decomposition is unique, the claim follows.

Since $D^k\nu=\nu\ne\mu$, $P_k$-almost every $\xi$ is different from $\nu$. Let $\mathcal K$ be the closure of
$\Erg\setminus\{\nu\}$. So $\lambda_k$ lies in the closed convex hull of $\mathcal K$. By Lemma~\ref{lem:expand}(c),
$\lambda_k\to\nu$. So $\nu$ lies in this closed convex hull as well. $\M$ is a compact convex metrizable
set, and the ergodic measure $\nu$ is an extreme point of it, hence also of the closed convex hull of
$\mathcal K$. By Milman's theorem \cite{Phelps} every extreme point of the closed convex hull of a compact set lies in the set,
if this hull is compact. So $\nu\in\mathcal K$. This is (c).
\end{proof}

\begin{proof}[Proof of the last statement]
Suppose that $\Erg$ is finite. By (b) $\nu$ is ergodic. By (c) there is no other ergodic measure, since a finite
set contains no sequence of elements different from $\nu$ that tends to $\nu$. So the number is 1 or infinite. If $\nu$ is ergodic and isolated in
$\Erg$, then by (c) $\Erg=\{\nu\}$. Conversely, if there is only one ergodic measure, then it is the only element of $\M$,
by the ergodic decomposition. So it is $\nu$, and it is isolated.
\end{proof}

\begin{corollary}\label{cor:lock}
The conjecture holds if and only if no ergodic measure on $X$ has the eigenvalue $-1$.
\end{corollary}

\begin{proof}
If no ergodic measure is locked, then every one is equal to $\nu$ by Lemma~\ref{lem:locked}. So $\Erg=\{\nu\}$, and by the ergodic
decomposition $\M=\{\nu\}$. Conversely, let $\nu$ be the only element of $\M$. Then $\nu$ is ergodic. Suppose that it is
locked, with $f$ as in the definition. As $D\nu=\nu$, \eqref{eq:T} shows that $(-1)^{x_0}f(\Delta x)$ is a $T$-invariant function on $B$. By
\eqref{eq:one-step} with $k=0$ the letter $x_0$ is uniform on $B$ and independent of $\Delta x$. So this function takes both values $\pm1$
with probability $\frac12$. This contradicts the ergodicity of $T$.
\end{proof}

\begin{remark}
Let $\mu\in\Erg\setminus\{\nu\}$. The proof of (c) shows, without the assumption that $\nu$ is ergodic, that every neighbourhood of
$\nu$ contains a mixture of ergodic measures $\xi\ne\nu$ with $D^k\xi=\mu$ for some $k$. The ergodicity of $\nu$ is used only to pass from
mixtures to single measures.
\end{remark}

\section{The growth of the tiles}\label{sec:growth}

From here on, $x$ has the law $\nu$. Theorem~\ref{thm:one} is not used.

\begin{proposition}\label{prop:growth}
There is a constant $\gamma$ with
$\frac1h\log L_h\to\gamma$ $\nu$-almost surely and $\frac1h\E_\nu\log L_h\to\gamma$. Moreover:
\begin{itemize}
\item[\textup{(a)}] the increments $\E_\nu\log L_h-\E_\nu\log L_{h-1}$, $h\ge1$, do not increase and tend to $\gamma$, and
$\gamma\ge\log\frac32$;
\item[\textup{(b)}] $\gamma<0.4054662$ \textup{(computer-assisted)};
\item[\textup{(c)}] if $\nu$ is ergodic, then $\gamma=\log\frac32$.
\end{itemize}
\end{proposition}

\begin{proof}
\emph{The increments.} Given $(U_h,l_0)$, site 0 is uniform in $Q_h$, by
Lemma~\ref{lem:nu}(a). The tile $Q_{h-1}$ is the child of $Q_h$ with the number $k_{h-1}$. So the
conditional probability that $k_{h-1}=\kappa$, given $U_h$, is the length of the child number $\kappa$ divided
by $L_h$. At the observed value this is $L_{h-1}/L_h$:
\begin{equation}\label{eq:ratio}
 \log L_h-\log L_{h-1}=-\log\nu(k_{h-1}=\kappa\mid U_h)\Big|_{\kappa=k_{h-1}}.
\end{equation}

\emph{A stationary sequence.} Extend $Z_1,Z_2,\ldots$ to a two-sided sequence $(Z_i)_{i\in\Z}$ of independent uniform
elements of $\Lab$, and let $\vartheta$ be the shift of this sequence, $Z_i\circ\vartheta=Z_{i+1}$. It is ergodic. (The shift $S$
of $x$ plays no role here.) By the reading from the top in the proof of Lemma~\ref{lem:address}(a), the first
$m\leq h$ entries of $U_h$ are one function $u_m$ of $Z_h,Z_{h-1},\ldots,Z_{h-m+1}$, the same for all $h\ge m$.
Let $J$ be the second coordinate of $Z_0$, let $\mathcal F_m$ be the $\sigma$-field of
$u_m(Z_0,Z_{-1},\ldots,Z_{-m+1})$, and put
\[
 \Phi_m=-\log P(J=\kappa\mid\mathcal F_m)\big|_{\kappa=J}.
\]
Since $k_{h-1}$ is the second coordinate of $Z_h$, \eqref{eq:ratio} says that $\log L_h-\log L_{h-1}=\Phi_h\circ\vartheta^h$. As $L_0=1$,
\begin{equation}\label{eq:sum}
 \log L_h=\sum_{i=1}^h\Phi_i\circ\vartheta^i.
\end{equation}

\emph{Convergence.} The $\sigma$-fields $\mathcal F_m$ increase. By L\'evy's theorem $\Phi_m\to\Phi_\infty$ almost surely, with
$\Phi_\infty<\infty$. Put $\Phi^*=\sup_m\Phi_m$. For fixed $\kappa$ and $t>0$ let $\tau$ be the first $m$ with $P(J=\kappa\mid\mathcal F_m)<e^{-t}$. Then
\[
 P(J=\kappa,\ \Phi^*>t)\le\sum_m\E\bigl[1_{\tau=m}P(J=\kappa\mid\mathcal F_m)\bigr]\le e^{-t}.
\]
So $P(\Phi^*>t)\le2e^{-t}$, and $\Phi^*$ is integrable. Put $R_N=\sup_{m\ge N}|\Phi_m-\Phi_\infty|\le\Phi^*$. Then
$\E R_N\to0$. For $h>N$,
\[
 \Bigl|\frac1h\sum_{i=1}^h\Phi_i\circ\vartheta^i-\frac1h\sum_{i=1}^h\Phi_\infty\circ\vartheta^i\Bigr|
 \le\frac1h\sum_{i=1}^N\Phi^*\circ\vartheta^i+\frac1h\sum_{i=1}^hR_N\circ\vartheta^i.
\]
By Birkhoff's theorem the upper limit of the right side is at most $\E R_N$ almost surely. Let $N\to\infty$. With
\eqref{eq:sum} this gives $\frac1h\log L_h\to\gamma:=\E\Phi_\infty$ almost surely. Also $\E\Phi_h\to\gamma$ by dominated convergence, so
$\frac1h\E_\nu\log L_h\to\gamma$.

(a) By \eqref{eq:sum} the increment number $h$ is $\E\Phi_h$. This is the conditional entropy of $J$ given $\mathcal F_h$, which does not
increase with $h$. By Jensen's inequality and Lemma~\ref{lem:nu}(a),
$\E_\nu\log L_h\ge-\log\E_\nu[1/L_h]=h\log\frac32$.

(b) By Lemma~\ref{lem:nu}(a), $\E_\nu\log L_h=3^{-h}\sum_uL_h(u)\log L_h(u)$, where $u$ runs through the
$2^h$ types. The lengths are integers, and $\sum_uL_h(u)=3^h$. For $h=17$ and $h=18$ all lengths were computed exactly and
the logarithms were enclosed in intervals. The increment for $h=18$ is $0.40546615127\ldots$. By (a) it is an upper bound for $\gamma$.

(c) Let $\nu$ be ergodic. For $y\in X$ let $\varrho_j(y)\in[1,2]$ be the mean of the letters of $y$ on $Q_j(y)$. The tile
$Q_h(x)$ consists of the runs of $x$ that belong to the sites of $Q_{h-1}(x^{(1)})$, and the letters of $x^{(1)}$ there
are their lengths. So $L_h(x)=L_{h-1}(x^{(1)})\,\varrho_{h-1}(x^{(1)})$, and by induction
\[
 \log L_h(x)=\sum_{i=1}^h\log\varrho_{h-i}\bigl(x^{(i)}\bigr).
\]
By Lemma~\ref{lem:nu}(c) every $x^{(i)}$, $i\ge1$, has the law $\nu^*$. Hence $\E_\nu\log L_h=\sum_{j=0}^{h-1}\E_{\nu^*}\log\varrho_j$. For
$\nu$-almost every $y$ both ends of $Q_j(y)$ move away from site 0 without bound. So by Birkhoff's
theorem for $S$, applied to the right and to the left, $\varrho_j(y)\to b(\nu)=\frac32$ for $\nu$-almost every $y$, hence for
$\nu^*$-almost every $y$. By bounded convergence $\E_{\nu^*}\log\varrho_j\to\log\frac32$, and so
$\frac1h\E_\nu\log L_h\to\log\frac32$.
\end{proof}

\section{Proof of Theorem \ref{thm:two}}\label{sec:windows}

Let $A_h(x)$ be the set of the points of $X$ with the same $h$-address as $x$, and let $W_n(x)$ be the set of all
$y\in X$ with $y_i=x_i$ for $|i|\le n$. So $\nu(A_h(x))=\frac12 3^{-h}$. We show that $W_n(x)$ lies between two sets
$A_h(x)$, with $h$ close to $(\log n)/\gamma$. We need two lemmas.

\begin{lemma}\label{lem:decode}
Let $x,y\in X$ agree on $[p,q]$ and let $s\in[p,q]$. Suppose that at least three $h$-tiles of $x$ lie strictly between the
$h$-tiles of $p$ and $s$, and at least three strictly between those of $s$ and $q$. Then $S^sx$ and $S^sy$ have the same $h$-address.
\end{lemma}

\begin{proof}
We claim for $0\le j\le h$: if the $j$-tile $I$ of $x$ lies between the $j$-tiles of $p$ and $q$, with at least three
$j$-tiles of $x$ strictly between $I$ and each of these two, then $I$ is a $j$-tile of $y$ with the same letter as in $x$.
For $j=0$ this is clear, since $x$ and $y$ agree on $[p,q]$.

Let the claim be true for $j<h$, and let $I$ be a $(j+1)$-tile of $x$ as in the claim for $j+1$. Let $I_1,\ldots,I_c$ be its
$j$-tiles, and $I_0$, $I_{c+1}$ the neighbouring ones. The three $(j+1)$-tiles to the right of $I$ have letters with a sum
of at least 4. So they contain at least four $j$-tiles, and the first of these is $I_{c+1}$. So at
least three $j$-tiles lie strictly between $I_{c+1}$ and the $j$-tile of $q$. The same is true on the left. Hence the claim
for $j$ applies to $I_0,\ldots,I_{c+1}$. They are $j$-tiles of $y$ with the same letters. The letters of $I_1,\ldots,I_c$ are
equal, and those of $I_0$ and $I_{c+1}$ are different from them. So $I$ is a $(j+1)$-tile of $y$, and its letter is $c$.

The assumption on $s$ holds also for all $j\le h$ in place of $h$, because every $h$-tile contains at least one
$j$-tile. So for all $j\le h$ the sequences $x$ and $y$ have the same $j$-tile at $s$, with the same letter. These tiles and letters give the
$h$-addresses of $S^sx$ and $S^sy$.
\end{proof}

\begin{lemma}\label{lem:neighbour}
For $i\ne0$ let $Q_h^{[i]}$ be the $i$th $h$-tile to the right of $Q_h$, or the $|i|$th to the left if $i<0$. For $a,t>0$,
\[
 \nu\bigl(L_h\le a,\ |Q_h^{[i]}|>t\bigr)\le a/t.
\]
\end{lemma}

\begin{proof}
If $x$ lies in the event, let site 0 send the mass $1/|Q_h^{[i]}|$ to every site of $Q_h^{[i]}$, in total 1. Let every other site send mass
by the same rule, as seen from that site. By invariance, the probability of the event, which is the mean mass
sent by site 0, is the mean mass received by site 0. This mass comes from the sites of one $h$-tile, namely
$Q_h^{[-i]}$. Only if this tile has at most $a$ sites do they send anything, and then each of them sends less than $1/t$.
\end{proof}

\begin{proposition}\label{prop:sandwich}
Let $0<\epsilon<1$, $h_+=\lceil(1+\epsilon)(\log n)/\gamma\rceil$ and $h_-=\lfloor(1-\epsilon)(\log n)/\gamma\rfloor$. For $\nu$-almost every $x$
there is $n_0$ such that for all $n\ge n_0$
\[
 A_{h_+}(x)\subseteq W_n(x)\subseteq A_{h_-}(x).
\]
\end{proposition}

\begin{proof}
\emph{Left inclusion.} Let $0<\epsilon'<\epsilon$, $n=2^k$ and $h=\lceil(1+\epsilon')(\log2^k)/\gamma\rceil$. By
Proposition~\ref{prop:growth}, almost surely $L_h\ge2^{k(1+\epsilon'/2)}$ for all large $k$. This is a condition on $U_h$. Given $(U_h,l_0)$, the offset is
uniform. So the probability that the condition holds and $Q_h\not\supseteq[-2^k,2^k]$ is at most $2\cdot2^{-k\epsilon'/2}$. The sum over $k$ is finite. So
by the Borel--Cantelli lemma $Q_h\supseteq[-2^k,2^k]$ for all large $k$. Tiles increase with $h$. So, comparing $n$ with the next power of 2, we get
$Q_{h_+}\supseteq[-n,n]$ for all large $n$. A point with the same $h_+$-address as $x$ has the same word on this tile, by
Lemma~\ref{lem:address}(a). So it lies in $W_n(x)$.

\emph{Right inclusion.} Choose $\delta>0$ with $(\gamma+2\delta)(1-\epsilon)<\gamma$. By Lemma~\ref{lem:neighbour} the probability that
$L_h\le e^{(\gamma+\delta)h}$, while one of the tiles $Q_h^{[i]}$ with $0<|i|\le8$ has more than $e^{(\gamma+2\delta)h}$ sites, is at most $16e^{-\delta h}$. By the
Borel--Cantelli lemma and Proposition~\ref{prop:growth}, almost surely for all large $h$
\begin{equation}\label{eq:small}
 Q_h\ \text{and all}\ Q_h^{[i]},\ 0<|i|\le8,\ \text{have at most}\ e^{(\gamma+2\delta)h}\ \text{sites}.
\end{equation}
For $h=h_-$ this number is at most $n^{1-\beta}$ with a fixed $\beta>0$. So for large $n$ these tiles lie in $[-n,n]$, eight of them on each
side of $Q_h$. Hence Lemma~\ref{lem:decode} applies to every $y\in W_n(x)$ with $p=-n$, $s=0$, $q=n$. So $y\in A_{h_-}(x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Put $\alpha=(\log3)/\gamma$. By Proposition~\ref{prop:sandwich},
\[
 \log2+h_-\log3\le-\log\nu(W_n(x))\le\log2+h_+\log3
\]
for large $n$. Divide by $\log n$, let $n\to\infty$ and then $\epsilon\to0$. This gives the claim for the windows $x_{[-n,n]}$.

Let $V$ be the set of the $y\in X$ with $y_i=x_i$ for $0\le i\le n$. As $V\supseteq W_n(x)$, $\nu(V)\ge n^{-\alpha+o(1)}$. For the other
direction let $h=h_-$ and let $s$ be the first site of $Q_h^{[4]}$. By \eqref{eq:small}, for large $n$ the tiles
$Q_h^{[1]},\ldots,Q_h^{[8]}$ lie in $[0,n]$. So Lemma~\ref{lem:decode} applies with $p=0$ and $q=n$: for every $y\in V$ the
points $S^sy$ and $S^sx$ have the same $h$-address. (Here $x$ is fixed, and so is $s$.) By invariance
$\nu(V)\le\frac12 3^{-h}$. The windows $x_{-n}\ldots x_0$ are treated in the same way.

(a) By Proposition~\ref{prop:growth}(a) and (b), $\log\frac32\le\gamma<0.4054662$. So
$\alpha\le\log3/\log\frac32=2.709511\ldots$ and $\alpha>\log3/0.4054662>2.7095$. (b) is Proposition~\ref{prop:growth}(c).
\end{proof}

\begin{remark}
By \eqref{eq:dekking}, $-\log\nu[w]$ and $D(w)\log3$ differ by at most $\log3$. So Theorem~\ref{thm:two} also says that the number of
derivatives after which a typical window of length $n$ is used up is $(1/\gamma+o(1))\log n$.
\end{remark}

\begin{remark}\label{rem:competitor}
Theorem~\ref{thm:one}(a) has a consequence for windows. Let $\eta\in\Erg$, $\eta\ne\nu$. For $\nu$-almost every $x$ the ratio $\eta(W_n(x))/\nu(W_n(x))$ converges
to the density at $x$ of the absolutely continuous part of $\eta$ with respect to $\nu$. As $\eta$ is singular to
$\nu$, this is 0. So another ergodic measure, if there is one, gives the windows of a $\nu$-typical sequence even less mass than $\nu$ does, for
all large $n$.
\end{remark}

\section{Two tasks}\label{sec:need}
By Theorem~\ref{thm:one} a proof of the conjecture can be split into two parts. The first is the ergodicity of $\nu$. If $\nu$ is not ergodic, more is
known about its components. For instance, those that are invariant under $C$ have a total mass of at most $81/202$, by version 1.2
of the note \cite{levels}. So a proof
that this mass is larger would prove ergodicity. We do not reproduce this here, because it needs a finer study of the eigenvalue
$-1$ and of related cocycles. The mass of a typical window under the component of $\nu$ that contains $x$, which is the frequency of the window in $x$ itself, is
studied in \cite{law}. The second part is to show that $\nu$ is isolated in $\Erg$. For this we have no partial result.

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} The results come from notes in the author's public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
Theorem~\ref{thm:one} is from the folder \path{results/structure/smooth-hull}, Theorems 3.3 and 3.5 there (first commit \texttt{68d0e12}, 19 December 2026,
23:01 UTC). Later versions changed the attribution of other conjectures and comments, not these theorems. Lemmas~\ref{lem:step}
and \ref{lem:locked} and Corollary~\ref{cor:lock} are from \path{results/entropy/information-gap}, Section 2
(first commit \texttt{2c63e56}, 18 December 2026, 01:29 UTC). Theorem~\ref{thm:two} is from \path{results/measures/dekking-law}, Theorem A(i), Theorem 6.1 and, for part (b),
Corollary 7.5 (first commit \texttt{0aef354}, 22 December 2026, 05:15 UTC; Corollary 7.5 was added on 23 December 2026).
This folder also has a program that computes the sum in Proposition~\ref{prop:growth}(b) in floating point. For this paper the sum was
computed again with a separate program, with exact lengths and interval arithmetic.

The proofs were rewritten for this paper. They are now self-contained except for standard theorems. The argument for
Theorem~\ref{thm:one}(c) no longer counts the ergodic measures above a given one, and the lower bound for $\gamma$ no longer uses the dimension of an
auxiliary measure. The uncountability in
Theorem~\ref{thm:one}(b) and Remark~\ref{rem:competitor} are short additions.

\emph{Use of AI.} The results were discovered with AI research tools, directed by the author. The text of this paper was written mainly by AI tools.

\emph{Checks.} According to the notes, Theorems 3.3 and 3.5 and the results of Section 2 of the second note were checked by independent blind
referees, and the repairs they asked for were made. The first version of the third note was checked by independent referees part by part and once as a whole, and Corollary
7.5 was read line by line by a further blind reader. All these referees were AI systems, not people. A further blind AI referee read the present
text, rebuilt every proof and recomputed the constants, and found no gap in the theorems. The repairs this referee asked for, one
of them in the wording of the proof of Lemma~\ref{lem:decode}, were made.
No person has checked the proofs line by line, and there has been no peer review by a journal.

\emph{Formal proof.} There is no formal proof of Theorem~\ref{thm:one}. The folder \path{lean} of the repository has Lean~4 files for
the three notes. For the first note they cover finite and combinatorial statements only, for the second constants, counting lemmas and finite identities.
Theorem~\ref{thm:two} is covered:
\begin{itemize}
\item \texttt{theorem\_61c} in \path{DkWindow.lean} and \texttt{theorem\_Ai} in \path{DkGamma.lean} (the exponent, for the three kinds of windows);
\item \texttt{exponent\_bounds} in \path{DkGamma.lean} (part (a));
\item \texttt{ergodic\_case} in \path{DkBack.lean} (part (b)).
\end{itemize}
According to \path{lean/README.md}, these proofs are checked by Lean's kernel, except for the constant $2.7095$, where the Lean
compiler is trusted as well. In these files $\nu$ is the unique invariant measure on $X$ all of whose derivatives are invariant under
$C$. The Lean files were written with AI tools too. A clean rebuild of the whole project has not been done yet: the files were checked in
pieces, with parts of the build reused from earlier runs.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the AI referees for the rest and, for
Theorem~\ref{thm:two}, on the formal proof. The author's ORCID is
\href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.


\begin{thebibliography}{99}

\bibitem{CH1} J. Cassaigne, R. Henry, \emph{The complexity of smooth words over binary alphabets}, European J.
Combin. \textbf{141} (2027), 104493; \href{https://arxiv.org/abs/2603.10733}{arXiv:2603.10733}.

\bibitem{CH2} J. Cassaigne, R. Henry, \emph{Smooth sequences over two letters of same parity}, preprint, 2026,
\href{https://arxiv.org/abs/2611.38850v2}{arXiv:2611.38850v2}.

\bibitem{Dekking} F. M. Dekking, \emph{What is the long range order in the Kolakoski sequence?}, in: R. V. Moody (ed.), The Mathematics of Long-Range
Aperiodic Order, NATO ASI Series C \textbf{489}, Kluwer, 1997, 115--125,
\href{https://doi.org/10.1007/978-94-015-8784-6_5}{doi:10.1007/978-94-015-8784-6\_5}. Page numbers in the text are those of the preprint, Report
95-100, Delft University of Technology, 1995.

\bibitem{JMPR} D. Jamet, I. Marcovici, L. Poirier, T. de la Rue, \emph{Frequency of patterns in smooth sequences
over the alphabet $\{1,3\}$}, preprint, 2026, \href{https://arxiv.org/abs/2604.11387}{arXiv:2604.11387}.

\bibitem{Keane} M. S. Keane, \emph{Ergodic theory and subshifts of finite type}, in: Ergodic theory, symbolic
dynamics, and hyperbolic spaces (Trieste, 1989), Oxford Univ. Press, New York, 1991, 35--70.

\bibitem{Kolakoski} W. Kolakoski, \emph{Self generating runs}, Problem 5304, Amer. Math. Monthly \textbf{72} (1965), 674.

\bibitem{MWW1} A. C. Mitchell, J. J. Walton, M. F. Whittaker, \emph{Self-similarity and chain mixing of the full Kolakoski shift}, preprint, 2026,
\href{https://arxiv.org/abs/2611.06878v2}{arXiv:2611.06878v2}.

\bibitem{MWW2} A. C. Mitchell, J. J. Walton, M. F. Whittaker, \emph{The bizarre behaviour of smooth sequences over $\{1,8n\}$}, preprint, 30 December 2026,
\href{https://arxiv.org/abs/2612.49060v1}{arXiv:2612.49060v1}.

\bibitem{Oldenburger} R. Oldenburger, \emph{Exponent trajectories in symbolic dynamics}, Trans. Amer. Math. Soc. \textbf{46} (1939), 453--466.

\bibitem{mixed} J. Paglino, \emph{Unequal letter frequencies in smooth sequences over two letters of different parity}, 2026,
\href{https://hexagonmath.org/2612.09337}{Hexagon 2612.09337}.

\bibitem{means} J. Paglino, \emph{Smooth sequences whose derivatives have different letter frequencies}, note, 2026,
\path{results/relatives/different-means} in the repository of Section~\ref{sec:availability}.

\bibitem{levels} J. Paglino, \emph{If Dekking's law is not ergodic, its balanced components have mass at most $27/67$}, note, version 1.2, 2026,
\path{results/structure/free-levels} in the same repository. The bound $81/202$ is Theorem A(b).

\bibitem{law} J. Paglino, \emph{The size of windows under Dekking's law on smooth words}, note, version 1.2, 2026,
\path{results/measures/dekking-law} in the same repository.

\bibitem{Phelps} R. R. Phelps, \emph{Lectures on Choquet's theorem}, 2nd ed., Lecture Notes in Mathematics 1757, Springer, 2001.

\bibitem{Sing} B. Sing, \emph{More Kolakoski sequences}, Integers \textbf{11B} (2011), Paper A14; \href{https://arxiv.org/abs/1009.4061}{arXiv:1009.4061}.

\end{thebibliography}
\end{document}